\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,tikz,fancyhdr,titlesec}
\usepackage[a4paper,top=25mm,bottom=24mm,left=26mm,right=26mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15\fi
\definecolor{ink}{HTML}{143C53}
\definecolor{sea}{HTML}{006B61}
\definecolor{rust}{HTML}{98411B}
\definecolor{grayblue}{HTML}{486172}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
pdfauthor={Nikita Miropolskiy},
pdftitle={A universal 32-symbol 2-tag system with optimal initial word length},
pdfsubject={Exact two-stack output, dynamic space and natural halting}}
\fancypagestyle{start}{\fancyhead{}}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\color{sea}\thesection}{0.65em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{sea}}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{1.1em}{.6em}
\titlespacing*{\subsection}{0pt}{.8em}{.32em}
\newtheoremstyle{statement}{6pt}{5pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\parthead}[1]{\par\smallskip\noindent{\sffamily\bfseries\color{sea}#1.}\enspace}
\newcommand{\sect}[1]{\clearpage\section{#1}}
\newcommand{\letter}[1]{\mathtt{#1}}
\newcommand{\R}{\mathcal R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\cat}{\mathbin{\Vert}}
\newcommand{\tx}[1]{\texttt{#1}}
\newcommand{\caph}[1]{{\sffamily\bfseries\color{ink}#1}}
\newcommand{\smallnote}[1]{\par\smallskip\noindent{\small\color{grayblue}#1\par}}
\newcommand{\keep}{\operatorname{KEEP}}
\newcommand{\drop}{\operatorname{DROP}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tail}{\operatorname{tail}}
\newcommand{\one}{\mathbf 1}
\newcommand{\sz}{m\log_2(m+1)}

\begin{document}
\thispagestyle{start}
\noindent{\sffamily\bfseries\color{sea} Theory of computation\quad / \quad Tag systems}
\hfill{\sffamily\small\color{rust}Version 1}\par
\smallskip\noindent{\color{ink}\rule{\linewidth}{.7pt}}\par
\vspace{.8em}
{\noindent\fontsize{22}{26}\selectfont\sffamily\bfseries\color{ink}
A universal 32-symbol 2-tag system\\
with optimal initial word length\par}
\vspace{.65em}
\noindent{\large Nikita Miropolskiy}\hfill{\small\href{https://orcid.org/0009-0002-7493-5514}{ORCID 0009-0002-7493-5514}}\par
\vspace{.8em}
\noindent\caph{Abstract}\quad
We give 32 fixed productions of length at most four for an ordinary deterministic
2-tag system. A program of \(m\) numbered instructions acting on two binary
stacks with \(n\) input bits compiles to a word of length \(O(\sz+n)\).
During an instruction starting with \(s\) live bits, even the intermediate
words have length \(O(\sz+s)\). The main difficulty is to reclaim space.
Two physical blocks encode a common stream, so that one block can be
shortened while the other retains all the data. On termination a fixed
decoder reads both stacks at exactly one step. The word then shrinks to a
single letter. Divergent runs are silent. A family of programs with many
distinct outputs gives a matching worst-case lower bound on initial length
for any fixed finite alphabet under this output convention.
\par
\section{Introduction}
A stack containing one bit can be the residue of a very large computation.
Can a fixed tag system give back the space occupied by the deleted bits?
A bound in terms of the largest stack seen so far would permit it to keep
that space forever. We give a bound in terms of the two stacks at the
\emph{start of each instruction}. We also charge the initial word for the
entire source program.

The construction uses one periodic binary word. A change of coordinates
turns prefix sums into shifts, allowing that word to select several blocks
at once. Four short blocks implement Boolean operations. The same
productions implement storage, duplication and a lossy filter. At the
instant of filtering we arrange for the output length to be independent
of the payload.

Our second question is how many letters it costs to store a program.
A row address occupies logarithmically many bits. An explicit procedure
broadcasts one comparison result to all required fields of a row.
Conversely, a program can use its branch destinations to print a table
of arbitrary binary words. Counting those outputs gives the lower bound
without requiring the compiler to preserve source syntax.
\smallnote{The optimum concerns worst-case initial word length for exact stack output. The alphabet size and the leading constant are open to improvement.}

\sect{Model and results}\label{sec:model}
An ordinary 2-tag table is a total function \(p:\Sigma\to\Sigma^*\).
For letters \(x,y\) and a word \(u\), one step is
\[
        xyu\ \longmapsto\ u\,p(x).
\]
There is no step at length zero or one. A decoder is a total computable
function of the current word, with values in
\(\{\bot\}\cup(\{0,1\}^*)^2\). It has no other input. A non-\(\bot\)
value is a report. We observe the initial word and every subsequent word.

\parthead{Source}
A program \(P\) has \(m\ge1\) rows numbered from zero. The initial row is
zero. The two stacks have their tops on the left. A push specifies a
stack, a bit and a successor. A pop specifies a stack and three successors
for empty, zero and one. On empty it leaves the stack unchanged. A jump
has one successor. A halt has none. All successors are valid row numbers.
The result is the ordered pair of final words, with lengths and all zeroes
preserved. Put \(D(m)=m\log_2(m+1)\).

\begin{theorem}[Fixed table and live space]\label{th:upper}
There exist a 32-symbol 2-tag table of maximum production length four,
one decoder and an effective encoder of \((P,u,v)\) with the following properties.
\begin{enumerate}
\setlength\itemsep{1pt}
\item The input length is \(O(D(m)+|u|+|v|)\). The clock and controller
layout depend only on \(P\).
\item If \(P\) halts, there is exactly one report, equal to its result.
Strictly later the target halts at the same singleton for all inputs.
If \(P\) diverges, the target runs forever without a report.
\item During a simulated instruction starting with \(s\) stack bits, the
target word has length \(O(D(m)+s)\). The constants are absolute.
\end{enumerate}
\end{theorem}

\begin{theorem}[Initial length]\label{th:lower}
Fix any deterministic evaluator on a fixed alphabet of size \(q\ge2\)
with a fixed decoder recovering the exact stack result. For programs
with at most \(m\) rows and exactly \(n\) input bits, the worst-case length
of an encoded starting word is \(\Omega_q(D(m)+n)\) as \(m\) grows,
uniformly in \(n\ge0\).
\end{theorem}

\noindent
The lower bound also permits a joint encoder that inspects the program
and the data together. It only requires that a given starting word determine
at most one answer. A reduction to the yes/no question of halting need
not preserve the many answers used in the proof.

\parthead{Universality}
Two stacks implement a tape. One holds the cells left of the head,
nearest first. The other begins at the head. Pop the scanned cell, using
a blank if absent. To move right, push the written cell onto the left
stack. To move left, push it onto the right stack and then push the
popped left cell or a blank there. A stationary move just replaces the
cell. Fixed-width binary codes and finite control implement any fixed
tape alphabet. Thus Theorem~\ref{th:upper} gives a universal table.

\sect{Context and structure of the simulation}
Cocke and Minsky proved universality at deletion number two
\cite{cm}. Their tape encoding uses two unary quantities, as reviewed
by Woods and Neary \cite[Section 2]{wn}. Woods and Neary
subsequently proved polynomial-time simulation via cyclic tag systems.
They explicitly allow the number of symbols in the simulating system to
depend on the cyclic program \cite[Section 4]{wn}.

Neary's direct simulation outline \cite[Section 5.3]{neary} represents
tape cells by pairs, adds a power-of-two counter and carries machine
state in decorated letters. The outline gives \(O(t^2\log t)\) time and
discusses \(O(t)\) space for a computation of time \(t\). In particular,
linear-size representations already occur in that work. One could fix
a universal source machine in a machine-dependent construction. This
observation alone supplies neither a count of the resulting letters
nor a bound on the space reclaimed after a pop.

A separate line of work seeks a small alphabet. The seven-symbol
construction in \cite{tag7} also uses an observable report before
natural halting. Here we measure the encoded program and the live
binary data together. We make no claim of a smallest alphabet, a first
linear-space simulation or an improved time bound.

\subsection*{What is stored where}
The physical word contains clock cells interspersed with eleven blocks.
Every block uses the same data alphabet. The blocks have fixed positions
relative to the \emph{clock cells}, even when their own lengths change.
The diagram omits the intervening clock cells.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[ink!7] (0,1.05) rectangle (14.35,1.81);
\node[ink] at (7.175,1.43) {\sffamily\bfseries One repeating sequence of selections};
\foreach \a/\b/\c/\d/\e in {0/2.40/{$U_0,U_1,U_2$}/{resize}/ink,2.55/6.40/{$A,\ v,\ B$}/{two stacks}/sea,6.55/10.55/{$\mathcal R$}/{finite controller}/ink,10.70/14.35/{$J,\ J_1,\ J',\ I$}/{accumulator}/sea}{
\pgfmathsetmacro{\midp}{.5*(\a+\b)}
\draw[->,thick,\e] (\midp,1.05)--(\midp,.66);
\fill[\e!8] (\a,-.43) rectangle (\b,.6);
\node[\e] at (\midp,.27) {\c};
\node[\e,font=\footnotesize\sffamily] at (\midp,-.15) {\d};}
\end{tikzpicture}
\end{center}
\noindent
\caph{Figure 1.} The order of the blocks matters. A prefix parity reaches
a block from its left. A second parity is common to the entire selection.

\parthead{Proof route}
Sections~\ref{sec:rules}--\ref{sec:ring} derive the selection mechanism
from elementary tag steps. Sections~\ref{sec:acc}--\ref{sec:size}
construct the finite control, the data interface and the change of
capacity. Sections~\ref{sec:slots}--\ref{sec:shrink} prove that this gives
two stacks. The remaining sections compile the program, account for
space, and prove the lower bound. The examples use a second, optimized
compiler. No experimental run is needed for either theorem.

\parthead{Conventions}
Bits lie in \(\F\). The symbol \(\oplus\) denotes XOR, \(\cat\)
concatenation, and \(\wt(V)\) the ordinary integer number of ones.
All positions start at zero. A physical bit is a coordinate of a stored
block. Logical coordinates, defined in Section~\ref{sec:ring}, describe
what the controller sees.

\sect{The table and the report}\label{sec:rules}
Write \(\letter E\) for the letter called \tx{\_} in the implementation.
In the table each token is one letter, including a name such as
\tx{xA1}. Spaces delimit letters. The empty append word is \(\varepsilon\).

\begin{center}
\small
\begin{tabular}{@{}ll@{\hspace{3.7em}}ll@{}}
\toprule
\caph{Head}&\caph{Append}&\caph{Head}&\caph{Append}\\
\midrule
\tx{E}&\(\varepsilon\)&\tx{R}&\tx{R X}\\
\tx{T}&\tx{L X}&\tx{X}&\tx{E D E}\\
\tx{D}&\tx{R L}&\tx{L}&\tx{E T E}\\
\midrule
\tx{sP0}&\tx{lP0 E}&\tx{sP1}&\tx{lP1 E}\\
\tx{lP0}&\tx{wP0 wP1}&\tx{lP1}&\tx{E wP0 wP1}\\
\tx{wP0}&\tx{sP0 xP0}&\tx{wP1}&\tx{sP1 xP1}\\
\tx{xP0}&\tx{dP0 dP0}&\tx{xP1}&\tx{dP1 dP1}\\
\tx{dP0}&\tx{lP0 lP0}&\tx{dP1}&\tx{lP1 lP1}\\
\midrule
\tx{sA0}&\tx{lA0 E}&\tx{sA1}&\tx{lA1 E}\\
\tx{lA0}&\tx{a0 b0}&\tx{lA1}&\tx{a1 b1}\\
\tx{a0}&\tx{sA0 xA0}&\tx{a1}&\tx{sA1 xA1}\\
\tx{b0}&\tx{sA0 xB0}&\tx{b1}&\tx{sA1 xB1}\\
\tx{xA0}&\tx{dA1 dA0}&\tx{xA1}&\tx{E dA1 dA0}\\
\tx{xB0}&\tx{dA0 dG0}&\tx{xB1}&\tx{dA1 dG1}\\
\tx{dG0}&\tx{E lA0 E lA0}&\tx{dG1}&\tx{lA1 lA1 E lA1}\\
\tx{dA0}&\tx{lA0 lA1}&\tx{dA1}&\tx{lA1 lA0}\\
\bottomrule
\end{tabular}
\end{center}
\noindent\caph{Table 1.} All productions, grouped into six header and erasure
letters, ten clock letters and sixteen block letters. All 32 append
words are distinct. Only \tx{E} has an empty production.

\parthead{Passes}
Starting with a word of length \(r\ge2\) whose first append word is
nonempty, take \(\lceil r/2\rceil\) steps. The result concatenates the
append words of positions \(0,2,4,\ldots\) in order. If \(r\) is odd, the
last deletion also consumes the first appended letter. This proves the
pass rule, including availability of the final pair. All working passes
below have a nonempty first production.

\parthead{Input}
A physical clock has \(K\) bits. Insert the eleven blocks of Figure~1
in distinct internal gaps of the clock. Represent clock bit \(i\) by
\(\letter{lP}i\ \letter E\) and block bit \(i\) by \(\letter{lA}i\ \letter E\),
where the suffix \(i\) is part of the letter name. Prepend \tx{R X}.
One pass gives the working form \(W\) with header \tx{R X}. A clock
bit \(i\) is now \(\letter E^i\ \letter{wP0}\ \letter{wP1}\), a block bit
\(i\) is \(\letter a i\ \letter b i\). The other possible working header
is \tx{T E}. Denote these header states by \(h=0,1\), respectively.

\parthead{Observation}
Only a word starting with \tx{L X} can report. We specify the data
decoder in Section~\ref{sec:join}. A malformed word gives \(\bot\).

\sect{From passes to an operation on blocks}\label{sec:block}
Write \(F(V)_i=\bigoplus_{j=0}^i V_j\). A \emph{tick} starts at \(W\).
During its first pass the clock cells give pairs
\(\letter{sP}j\ \letter{xP}j\), where \(j\) is the inclusive clock prefix
parity. An extra \(\letter E\) changes alignment and contributes no
letters when read. A block in \(W\) has even encoded length. If its incoming
alignment is even we call it \emph{selected}. Its pairs give
\(\letter{sA}i\ \letter{xA}i\). In odd alignment they give
\(\letter{sA}i\ \letter{xB}i\). Write \(\beta\) for the whole clock parity.

\parthead{Inactive tick}
If \(\beta=0\), the header produced is \tx{R X} for \(h=0\) and
\tx{L X} for \(h=1\). In the first case the next pass reads the
\tx{s} letters, and one more pass restores \(W\) with clock \(F(V_{\rm clk})\)
and unchanged blocks. In the second case a report is ready.

\parthead{Active tick}
If \(\beta=1\), the odd pass consumes the first letter of the new header.
The remaining \tx{X} produces \tx{E D E}, losing its initial \tx{E}
in the next odd pass. This pass reads the \tx{x} letters.
The new word starts with \tx{D E}. Let \(p\) be the parity of the
prefix already traversed at a block in this D pass, and \(q\) the parity
of its whole input word. Only the selected \tx{xA1} contributions change
parity. Hence \(p\) is the XOR of earlier selected bits and \(q\) the XOR
of all selected bits, both computed before the update.

The D pass has even-length append words. Its output starts with
\tx{R L}, losing \tx{R} when \(q=1\). The fourth pass reads side \(q\)
of the pairs and restores \(W\) with \(h=q\). In the odd case
\tx{L} gives \tx{E T E} with the first letter consumed. The identical
clock copies on both sides give the updated clock \(F(V_{\rm clk})\).

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
\caph{Block action}&\caph{Replacement for physical \(V\)}&\caph{Change to \(p\)}\\
\midrule
Selected & \(F(V)\oplus(1\oplus p\oplus q)\one\)& XOR with \(\wt(V)\bmod 2\)\\
Passive, \(p=0\)& \(V\oplus q\one\)&none\\
Passive, \(p=q=1\)&repeat each bit twice&none\\
Passive, \(p=1,q=0\)& \(1^{\wt(V)}\)&none\\
\bottomrule
\end{tabular}
\end{center}
\noindent\caph{Table 2.} In the first row \tx{dA1 dA0} is read according to
the inclusive prefix. In the passive case the D pass reads \tx{dA} at
\(p=0\) and \tx{dG} at \(p=1\). Taking side \(q\) gives the last three
rows. For example, at \(p=1\), \tx{dG0} contributes two erasure
letters on side zero and two zero cells on side one. Likewise
\tx{dG1} contributes a one cell and an erasure letter on side zero,
and two one cells on side one. Thus side zero retains only the ones.
In each use of the filter its output has positive length.

\parthead{Unique report}
\tx{X} is born only as the second letter of \tx{R X} or \tx{L X}.
The latter pair comes only from \tx{T}, read at the start of \(W\).
On an active tick its \tx{L} is consumed as the second letter of a
deletion before it can reach the head. This excludes reports even
inside a pass. From a report of length \(2r\), the next \(r\) steps give
length \(2r+1\) with \tx{E} at every even position. The new \tx{T} is
skipped. Another \(r\) steps leave just \tx{E}.

\sect{Addressing blocks with one clock}\label{sec:ring}
For \(N\) a power of two, identify \(V\) with the polynomial
\(\sum_{i=0}^{N-1}V_i z^i\) over \(\F\). The logical word is
\[
 (T_NV)_j=\bigoplus_{i\supseteq j} V_i ,
 \qquad (T_NV)(z)=V(1+z).
\]
In the subscript condition every one-bit of \(j\) is a one-bit of \(i\).
The polynomial formula follows by factoring \((1+z)^i\) into factors
\(1+z^{2^r}\) for the set bits \(r\) of \(i\). Thus \(T_N^2=1\).
The head of \(T_NV\) is physical parity. Write \(e_i^{(N)}\) for the unit
vector at position \(N-1-i\). Then \(T_N\one=e_0^{(N)}\).

\begin{lemma}[Shift]\label{lem:shift}
\(T_N F(V)\) is the left cyclic shift of \(T_NV\).
\end{lemma}
\begin{proof}
In \(\F[z]/(z^N)\), \(F\) multiplies by \((1+z)^{-1}\).
Substitution \(z\mapsto1+z\) sends this ring isomorphically to
\(\F[z]/(1+z^N)\), since \((1+z)^N=1+z^N\). Multiplication by
\(z^{-1}\) there is the indicated cyclic shift.
\end{proof}
A selected logical ring therefore shifts and appends its old head XOR
\(1\oplus p\oplus q\). A passive ring with \(p=0\) toggles just its
last logical position by \(q\).

\subsection*{Realizing a prescribed sequence of subsets}
Initialize the physical clock with \(T_KY\), for a binary word \(Y\) of
power-of-two length \(K\). At tick \(t\) we have \(\beta=Y_t\), with
indices modulo \(K\). An address \(d\) is the number of clock cells
to the right of a block. Its incoming alignment is coordinate \(K-1-d\)
of the updated physical clock. By the shift lemma the supersets of this
index are \(K-1-j\) for \(j\subseteq d\), so the alignment is
\[
       \bigoplus_{j\subseteq d}Y_{t-j}.
\]
On an active tick the block is selected precisely when the sum over
\emph{nonzero} submasks is one.

\begin{lemma}[Clock]\label{lem:clock}
Any finite list of \(r\ge1\) prescribed selections can be repeated with
\(K=O(r)\). Each selection can be followed by a safe reset except for
one designated test followed by an inactive tick.
\end{lemma}
\begin{proof}
Use the eleven distances \(2\cdot4^i\), \(0\le i<11\), in decreasing order.
At a command centre \(t\) set \(Y_t=1\) and set \(Y_{t-d}=1\) for
each requested block. Each distance has only itself as a nonzero
submask. No positive difference between distances is a distance, so
preparation pulses select nothing. Put a one at \(t+1\) for a reset,
or a zero for the test. Even distances make every reset an empty
selection, setting \(h=0\). Space centres more than twice the largest
distance plus two apart, including across the wrap. Start with space for
the first preparation pulses and round up to a power of two. These
spacings are absolute constants. All unspecified entries are zero.
\end{proof}

\parthead{A short example}
For distances 2 and 8 and desired selection of both blocks at \(t\),
place pulses at \(t-8,t-2,t,t+1\). The gap of six between preparation
pulses hits neither address. At \(t\) both delayed bits are one.
At \(t+1\) both are zero. Inactive ticks between these pulses still
advance the clock, without changing any data.

\sect{Boolean control on a ring}\label{sec:acc}
Let \(\R\) be a control ring of even power-of-two length \(H\).
Its four successors form the accumulator
\(S(a)=(1,1^{1+a},1,1)\), where each entry is a physical word.
A hex digit \(u\) selects these four blocks with mask \(u\oplus8\),
least significant bit first. In a control word the first digit also selects
\(\R\). Unless specified otherwise all six earlier blocks are passive.
Every digit stands for a selection with the protection of Lemma~\ref{lem:clock}.

Let \(c\) be the logical head of \(\R\) and \(p\) the incoming prefix on
the first digit. Set \(x=p\oplus c\). Write \(Q\) for the XOR of all
the \(q\)'s of the word. Exactly one shift occurs. Subsequent digits
toggle its new last bit, so that bit ends at \(1\oplus x\oplus Q\).

\begin{center}\small
\begin{tabular}{@{}rll@{\hspace{2em}}rll@{}}
\toprule
\(j\)&\caph{KEEP}&\caph{DROP}&\(j\)&\caph{KEEP}&\caph{DROP}\\
\midrule
0&\tx{01256f}&\tx{765d}&8&\tx{0d065d}&\tx{13475d}\\
1&\tx{007c3565d}&\tx{11206055d}&9&\tx{00305c5c}&\tx{1356019}\\
2&\tx{07c3565d}&\tx{106c3565d}&10&\tx{076025670}&\tx{14c256670}\\
3&\tx{0130d50b}&\tx{756c5e}&11&\tx{027c20d5c}&\tx{12067055d}\\
4&\tx{02475d}&\tx{3465d}&12&\tx{010e}&\tx{365d}\\
5&\tx{0076025670}&\tx{15c25667f}&13&\tx{0077605c}&\tx{135476f}\\
6&\tx{0305c5c}&\tx{102575d}&14&\tx{077605c}&\tx{102576e}\\
7&\tx{02077055d}&\tx{137c20d5c}&15&\tx{012b55d}&\tx{76f5c}\\
\bottomrule
\end{tabular}
\end{center}
\noindent\caph{Table 3.} Both columns leave \(S(f_j(a,x))\), where
\(f_j(a,x)\) is bit \(2a+x\) of \(j\), counting from the low end.
KEEP appends \(x\) to \(\R\), DROP appends zero.

\parthead{Finite verification}
For each row and each \(a,x\in\{0,1\}\), start with \(S(a)\) and \(Q=0\).
At each digit start the prefix at \(x\) for the first digit and zero
thereafter. XOR that initial prefix with the parities of the selected
short words to obtain \(q\). Apply Table~2 to the four words from left
to right, using the old parities, and add \(q\) to \(Q\) modulo two.
This gives the states in the caption and \(Q=1\) for KEEP,
\(Q=1\oplus x\) for DROP. The 128 substitutions are also reproduced by
the supplied checker directly from Table~1.

\parthead{Two writes}
On two consecutive blank positions with \(p=0\), \tx{3eb} writes \(a\)
and leaves \((a,1^{1+a},1,1)\). From there \tx{65d} writes \(a\) and
returns \(S(0)\), while \tx{07f} writes \(a\) and returns \(S(a)\).
These four cases follow by the same substitution. The latter pair of
words makes it possible to copy a predicate an arbitrary number of
times in one scan.

\parthead{Circuits}
Store a bit twice. Index 12 passes a position, 10 loads it, 1 performs
NOR, and 6 performs XOR. Load and combine inputs, write into fresh
pairs, and clear exhausted pairs with DROP. This realizes any finite
acyclic Boolean circuit in topological order. Moving to a prescribed
position takes fewer than \(H\) passes of index 12.

\sect{The data stream and its interface}\label{sec:exchange}
The six blocks preceding \(\R\) have physical words
\[
              (t),\ (t),\ (t),\ A=k\cat U,\ (v),\ B .
\]
At a byte boundary \(k,t\) are known to the controller.
Use logical rings
\(A_*=T(U\cat v)\) and \(B_*=T(B)\) of power-of-two lengths.
When the lengths agree, the useful stream is
\[
              Z=(A_*\oplus B_*)\cat B_* .                 \tag{1}
\]
Conversely, if \(Z=L\cat R\) in equal halves, take \(A_*=L\oplus R\)
and \(B_*=R\). Apply \(T\) again to obtain physical coordinates,
splitting off \(v\). At initialization \(k=t=0\).

\begin{lemma}[Exchange]\label{lem:exchange}
Let \(a,b\) be the two logical heads. With a chosen bit \(r\) at the
head of \(\R\), perform \(\drop_{10}\) selecting \(A,v,B\) as well on
the first digit. Save the resulting accumulator into two following
blanks with \tx{3eb}, \tx{65d}. The recovered datum is \(d=a\oplus b\).
The update is
\begin{align*}
 x&=k\oplus d\oplus r, & k'&=k\oplus x=d\oplus r,\\
 A_*'&=\tail(A_*)\cat(b\oplus r),&
 B_*'&=\tail(B_*)\cat r,\\
 t'&=t\oplus 1\oplus x.&&
\end{align*}
In particular, at equal lengths the stream loses its first bit \(d\)
and appends \(r\).
\end{lemma}
\begin{proof}
The selected blocks are consecutive. The prefixes before \(U\cat v\),
\(B\) and \(\R\) are \(k,k\oplus a,k\oplus a\oplus b\).
Table~3 gives \(Q=1\oplus x\). The shift formula for \(A_*\)
therefore appends \(a\oplus1\oplus k\oplus Q=b\oplus r\).
For \(B_*\) it appends \(b\oplus1\oplus k\oplus a\oplus Q=r\).
The leading physical bit becomes \(k\oplus1\oplus Q\), and the front
bits toggle by \(Q\). The two writes cancel one another's effect on
all earlier blocks. The controller knows \(k,r\) and receives \(x\),
so it recovers \(d\). Substitution in (1) proves the last assertion.
\end{proof}

\parthead{A four-bit example}
Suppose the two logical rings are \(\tx{1011}\) and \(\tx{0110}\).
Their stream is \(\tx{1101}\cat\tx{0110}\).
With \(r=1\), the first ring appends \(0\oplus1\) and the second
appends 1. The new rings \(\tx{0111}\) and \(\tx{1101}\) give
\(\tx{1010}\cat\tx{1101}\). The old leading 1 has gone and the new
1 has entered at the far end. This example illustrates the interface
before imposing the slot format.

\parthead{Side effects of control}
On a segment of \(\ell\) control words involving no earlier block,
each earlier bit toggles by the same amount. If the logical parity of
\(\R\) changes from \(P_0\) to \(P_1\), the net toggle is
\[
             (\ell\bmod2)\oplus P_0\oplus P_1.             \tag{2}
\]
Indeed each shift replacing \(c\) by \(y\) contributes \(1\oplus c\oplus y\).
The parity terms telescope. Between even positions, paired fields
therefore cost no net inversion. To prepare single output bits in
blanks, first XOR their sum into a reserved bit. This balances the
parity of the whole segment. A single write can use two blanks and
clear its second copy on the next lap.

\sect{A conditional change of capacity}\label{sec:size}
Resizing has to work with one fixed sequence of selections. At the
start of this operation let \(v=0\) and let the accumulator be \(S(0)\).
Three mutually exclusive flags \(g,f,h_B\) request growth, filtering
\(A\), or filtering \(B\). Put \(u=h_B\) and
\(z=1\oplus t\oplus g\oplus f\oplus u\).
On a real resize \(k=0\). The all-zero choice must work for either \(k\).

\parthead{Sixteen control positions}
Use the word \tx{7d} at each position. On its first digit also select
front blocks according to the middle row below, a decimal mask on the
six blocks in physical order, low bit first. The bottom row gives the
logical bit at the current control position.
\begin{center}\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l*{16}{c}@{}}
\toprule
\caph{Step}&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16\\
\midrule
Mask&0&5&0&20&0&0&16&0&0&0&6&3&5&1&0&0\\
Bit&\(1\oplus g\oplus u\)&1&\(g\oplus f\)&\(u\)&\(u\)&1&0&1&\(u\)&\(z\)&0&0&0&\(z\)&\(u\)&0\\
\bottomrule
\end{tabular}
\end{center}
At the first digit all short blocks are selected. Their input parity
is zero and their next state is \((0,1,0,1)\). The second digit gives
\(q=0\) and restores \(S(0)\). Each control position becomes one.
Write \(\delta(V)\) for bitwise duplication and
\(c_0(V)=|V|-\wt(V)\) for the zero count.

\begin{lemma}[Size operation]\label{lem:size}
The sixteen words return \(v\) to zero and all three front bits to
\(t\oplus g\oplus f\). The large physical blocks have the following values.
\begin{center}\normalfont\small
\begin{tabular}{@{}llll@{}}
\toprule
\caph{Request}&\caph{New \(A\)}&\caph{New \(B\)}&\caph{New \(k\)}\\
\midrule
None & \(A\)&\(B\)&\(k\)\\
Grow & \(\delta(A)\)&\(\delta(B)\)&0\\
Filter \(A\)&\(1^{c_0(A)}\)&\(\overline B\)&1\\
Filter \(B\)&\(A\)&\(0^{c_0(B)}\)&0\\
\bottomrule
\end{tabular}
\end{center}
A filtered block must have positive zero count on entry.
\end{lemma}
\begin{proof}
Neither large block is selected. Apply Table~2 to the three front words
and \(v\), updating the prefix on selected words only. The XOR of \(q\)
over steps 1--3 is \(f\oplus u\), which is also \(v\) just before step 4.
At step 4 the prefixes at \(A,B\) are \(g\oplus f,g\oplus u\),
respectively, and \(q=g\). The new \(v\) is \(1\oplus u\).
At every other step both prefixes vanish.
For a direct check, the prefix after \(B\) is zero except at step 4,
where it is \(g\oplus u\). Thus \(q\) is the displayed control bit
except for step 4. The XOR of the \(q\) values in steps 5--16 is \(u\). Substitution in
the remaining front words gives the stated front bits and \(v=0\).
The large blocks are complemented before either filter. Hence the
ones counted there are precisely the old zeroes. The final toggle
in the \(B\)-filter case turns the resulting ones into zeroes.
\end{proof}

\sect{Two stacks in one stream}\label{sec:slots}
Use \(C\) slots of eight bits, each of the form
\(\phi\,0\,c_2\,0\,c_1\,0\,c_0\,0\).
We display a slot by the integer \(8\phi+4c_2+2c_1+c_0\).
Its mark \(\phi\) is independent of the code \(4c_2+2c_1+c_0\).
A \emph{raw} byte, in contrast, denotes all eight bits, most significant first.

\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
\caph{Code}&0&1&2&3&4&5&6\\
\midrule
Meaning&hole&end&\(A:0\)&\(A:1\)&\(B:0\)&\(B:1\)&separator\\
\bottomrule
\end{tabular}
\end{center}

\parthead{Canonical form}
Holes come first, followed by live slots, a separator, and an unmarked
end. Read each stack from left to right, ignoring the other. Initially
place the first stack before the second. The \(C/4-1\) slots immediately
before the end are marked. For \(s\) live bits take \(C\) initially to be
the least power of two strictly greater than \(s+2\). At instruction
boundaries we maintain
\[
                        C/4<s+2<C .                       \tag{3}
\]
The two logical rings each have length \(4C\).

\parthead{Executing a row}
One clock period exchanges one byte. Its outgoing byte must be chosen
\emph{before} receiving the incoming one. Start by sending a temporary
end, then send the edited version of the preceding slot. A push fills the
first hole. A pop erases the first slot of the requested stack, choosing
the successor by the bit found there. Neither edit changes a mark.
Update the address on the first edit and set a done bit suppressing all
further edits and address changes. If no edit occurs, choose the successor
at the old end (empty pop, jump or self-loop for halt). Flush the actual
end while consuming the temporary one. Thus every old slot has been
processed exactly once. A new push precedes all older bits of its stack.

\parthead{Stable compaction}
Use two temporary ends, keeping a pending output and a held slot.
Hold the first non-end slot. Compare the held slot with each successive
non-end slot. Swap their codes only for an occupied slot followed by a
hole. Independently replace the two marks by their minimum and maximum.
Queue the left result to send next and hold the right result. Upon
reading the old end, flush the held slot and the end while removing the
two temporaries. The separator counts as occupied and stays last among
the occupied codes.

Repeat while either track changed. Each hole with an occupied predecessor
passes exactly one such predecessor per sweep. The same reasoning applies
to zeroes on the mark track. Thus \(O(C)\) sweeps suffice. A clean sweep
records whether there was a hole and whether any occupied slot was
unmarked, excluding the end. Grow if no hole remains. Shrink if holes
remain and all occupied slots are marked. Otherwise (3) holds and the
next instruction can start, or a halt can be reported.

\sect{Doubling and preparing to halve}\label{sec:grow}
Write \(s'\) for the number of live bits after the edit. Since
\(|s'-s|\le1\), growth occurs exactly at \(s'+2=C\) and shrinkage
at \(s'+2=C/4\). In particular \(C=4\) can never shrink. Replacing
\(C\) by \(2C\) or \(C/2\), respectively, restores both strict inequalities
in (3). We show that each change preserves the stacks and gives the
right number of marks. Run stable compaction again after either change.

\subsection*{Doubling}
Put \(N=4C\). Lemma~\ref{lem:size} duplicates every physical bit.
As a polynomial, \(\delta(V)=(1+z)V(z^2)\). Substituting \(1+z\) for
\(z\) gives the enlarged logical second ring \(zB_*(z^2)\). In the
first ring \(k=v=0\) at this operation. Removing the new lead zero
from \(\delta(0\cat U)\) and appending zero gives \(z\,\delta(U\cat 0)\).
Its logical value is \(z(1+z)A_*(z^2)\). Here the coefficient at the
old last position of \(A_*\) is zero, so no term is lost.

By (1), the odd positions of the enlarged stream reproduce the old
stream in order. For each pair of new bytes, read positions 1 and 5
in each byte. These give the four significant bits of the old slot.
Positions 3 and 7 in each byte are zero. A two-byte delay suffices to
emit the recovered slot followed by a hole carrying its mark. For the
old end emit a marked hole followed by the new end. Flush the last pair
against the two temporary bytes. The mark count is now
\(2(C/4-1)+1=2C/4-1\), as required.

\subsection*{Preparing the smaller stream}
Let \(M=2C\) be the number of bits in a quarter of the old stream.
From now on write \(e_i=e_i^{(M)}\). At the shrink threshold the last
quarter contains precisely the live slots, separator and end. Its
\(C/4-1\) marked slots form a nonempty odd-length run. Retain every
second mark, starting with the second. This leaves \(C/8-1\) marks
and in particular an unmarked separator.

Insert raw byte 2 in the last hole before the marked run. This is the
ordinary representation of an end. With two temporary bytes and one
held slot the controller sees the first old mark before committing
the preceding hole. Detect the old end on input and replace it by raw
byte 6, i.e.\ \tx{00000110}, when flushing. The resulting stream is
\[
 Z=0^M\cat0^M\cat e_1\cat D,\qquad A_*=B_*=e_1\cat D.
\]
In \(D\) all odd positions vanish except \(M-3\). Its last bit is zero.
The two extra markers force a weight identity independent of the stack
contents. Neither marker requires measuring \(M\) with the controller.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \a/\b/\c/\d in {0/{$0^M$}/{00\enspace 00}/ink,1/{$0^M$}/{00\enspace 00}/ink,2/{$e_1$}/{00\enspace 02}/sea,3/{$D$}/{28\enspace 06}/rust}{
\pgfmathsetmacro{\midp}{3.56*\a+1.72}
\fill[\d!8] (3.56*\a,0) rectangle +(3.44,1.1);
\node[\d] at (\midp,.81) {\b};
\node[\d,font=\ttfamily\small] at (\midp,.31) {\c};}
\end{tikzpicture}
\end{center}
\noindent\caph{Figure 2.} The first possible shrink, \(C=8\), with both
stacks empty. Each quarter contains two bytes, shown in hexadecimal.
The separator has raw byte \tx{28} in hex (40 in decimal). The altered
end has raw byte \tx{06}.

\sect{Halving without losing data}\label{sec:shrink}
\begin{lemma}[Two filters]
Starting from the prepared stream, two applications of
Lemma~\ref{lem:size}, separated by a single traversal of the longer
ring, halve the capacity and retain both stacks.
\end{lemma}
\begin{proof}
For \(M\) a power of two the subset formula gives
\[
 T_{2M}(L\cat R)=(T_M L\oplus T_M R)\cat T_M R .
\]
The physical halves of \(U\cat v\) are thus \(Te_1\oplus TD\) and
\(TD\). The set bits of \(Te_1\) are exactly the even positions.
Together the two halves contribute \(M/2\) ones at even positions.
At odd positions only the term \(M-3\) of \(D\) can contribute. This
index has all bits set except the bit of value two, hence has \(M/4\)
odd submasks. Both halves contribute those ones, for total weight
\(M/2+2(M/4)=M\). Replacing the final \(v=0\) by the leading \(k=0\)
preserves the weight.

Filter \(A\). The result is \(1^M\) and \(B\) is complemented. Hence
\(k=1\) and
\[
       A_*=\one\oplus e_0,\qquad B_*=e_1\cat(D\oplus e_0).
\]
For the next \(2M\) exchanges send \(0^M\cat(e_2\oplus e_0)\). By
Lemma~\ref{lem:exchange} the successive received halves and the shorter
ring at the ends of the halves are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
\caph{Part}&\caph{Received \(a\oplus b\)}&\caph{New \(A_*\)}\\
\midrule
First & \(\one\oplus e_0\oplus e_1\)&\(e_1\)\\
Second & \(D\oplus e_0\oplus e_1\)&\(D\oplus e_2\)\\
\bottomrule
\end{tabular}
\end{center}
The first half has significant values 15 and 14 only. In the second,
the unmarked separator of value 6 occurs uniquely just before the last
byte. Thus the controller sends zeroes until this separator, then raw
byte 5 exactly once. It also receives raw byte 5 on this last exchange
of bytes, restoring \(k=0\). The last incoming and outgoing bits of
\(B_*\) are both one, so \(v=0\).

Now \(B_*=0^M\cat(e_2\oplus e_0)\). Both physical halves equal
\(T(e_2\oplus e_0)\), of weight \(M/2\) since \(Te_0=\one\) and
\(Te_2\) has weight \(M/2\). Filter \(B\) to \(M\) zeroes. By (1),
\(Z=(D\oplus e_2)\cat0^M\). The last byte of the first half is again
raw 2. Send a hole, then copy with one byte of delay through that end,
flushing it against one hole. The remaining holes now precede the
payload. Sorting restores the marks.
\end{proof}

\parthead{Boundary bits}
The final bit of \(A_*\) equals \(v\). At byte boundaries the incoming
\(b\) and sent \(r\) at the last bit are zero by padding, including
the odd positions used after doubling, except for the matching ones
above. Hence \(v'=b\oplus r=0\). On each actual resize the last received
and sent bits agree, so \(k'=d\oplus r=0\) as required.

\sect{Fetching one instruction}\label{sec:lookup}
A circuit with a separate long wire traversal for each bit of every row
could waste a logarithmic factor in clock length. We instead arrange the
data so that a comparison is followed by a sequential broadcast.
Let
\[
 b=\max(1,\lceil\log_2 m\rceil),\qquad w=8+3b.
\]
Encode each instruction by eight indicator bits (four pushes, two pops,
jump, halt), then three \(b\)-bit destinations, low bit first. Repeat
a single destination three times. Use the current address for a halt.
Order the destinations of a pop by empty, zero, one.

\begin{lemma}[Sequential lookup]\label{lem:look}
For a control ring of length \(H\) with room for the paired address
and \(6w\) free positions, a fixed sequence of \(O(mH)\) selections
fetches the row at any valid address. It preserves the address.
\end{lemma}
\begin{proof}
Allocate \(w\) consecutive groups, each consisting of three pairs
\(X_i,M_i,R_i\), initially blank. For each row \(r=0,\ldots,m-1\)
do the following four scans in order.

\parthead{Compare}
Load the first address bit or its complement with KEEP of index 10
or 5. Intersect with subsequent literals using index 8 or 4. Pass the
duplicate positions with index 12. This gives \(a=[\mathrm{PC}=r]\).

\parthead{Broadcast}
In group \(i\) consider bit \((i-r)\bmod w\) of the constant row.
For a one, write \(a\) into \(M_i\) with \tx{3eb}, \tx{07f}. For a
zero pass the blank pair. All intervening positions preserve \(a\).
All choices of control words are made when compiling \(P\).

\parthead{Combine}
For each group use DROP of indices \(10,12,6,12\) on \(X_i,M_i\).
This loads the old value, combines it with the new contribution by
XOR and clears both pairs. Write the result into \(R_i\) with
\tx{3eb}, \tx{65d}.

\parthead{Advance}
Load and erase \(R_i\) with DROP of indices \(10,12\).
Write into \(X_{i+1\bmod w}\). Perform the wrap last. Each destination
was cleared during the previous scan.

After \(r\) rows the \(X_i\)'s hold the XOR of the first \(r\) enabled
contributions, rotated right by \(r\) groups. The other two pairs per
group are blank. This follows by induction from the column convention
in the broadcast. Exactly one contribution is enabled. After \(m\) rows
the offset is known and can be incorporated in the circuit addresses.
Each scan makes a bounded number of laps, even at the final wrap.
Every position costs a bounded number of selections by Table~3.
\end{proof}

\noindent
The rest of the controller chooses or retains a destination by a constant
number of \(b\)-bit multiplexers. The slot logic, including all flags,
two buffers and the tests for markers, has constant size. Thus only
\(O(b)\) further gates are needed.

\sect{Assembly and decoding}\label{sec:join}
Choose \(H\) to be the next power of two large enough for the layout
below. The head starts at position zero. Logical state bits are paired.
The initial state holds execution mode, a pending end, an empty held slot,
zero flags, address zero and \(k=t=0\). All other positions are zero.
Apply \(T_H\) to store this ring. The short blocks start at \(S(0)\).

\begin{center}\small
\begin{tabular}{@{}rl@{}}
\toprule
\caph{Positions}&\caph{Purpose in one period}\\
\midrule
0--23 & Eight triples, each an outgoing bit and two blank receivers\\
24--39 & Sixteen bits of the size operation\\
40--43 & Parity bit at 42, other positions blank\\
44--45 & Two copies of the report flag\\
46 onward & State, address, lookup area and circuit temporaries\\
\bottomrule
\end{tabular}
\end{center}

\parthead{From position 0 to 24}
Fetch the row and compute the eight outgoing bits from the old state.
Update the parity bit as in (2), store the singles and return to zero.
Apply Lemma~\ref{lem:exchange} eight times, leaving each triple
\(0,x,x\). The next circuit recovers the received bits successively using
\(d=x\oplus k\oplus r\) and \(k'=k\oplus x\). The front bit after eight
exchanges is the old \(t\) XOR the eight \(x\)'s.

\parthead{From position 24 to 44}
Compute the slot transition, new state, size bits and report flag.
In the saved state account for the upcoming size changes to \(k,t\).
Erase used inputs and scratch pairs, balance the sixteen singles with
position 42, and return to 24. Finish with \(S(0)\), using
\(\drop_0\) on a spare blank if necessary. Perform the sixteen size
words, clear the resulting ones with \(\drop_0\) on a later lap and
advance to 44. The clearing has even total parity effect. All movements
between operations use \(\keep_{12}\).

\parthead{The test}
Set the flag precisely on accepting a clean, correctly sized stream
with a halt at the current address. Load its first copy with
\(\keep_{10}\), toggling earlier blocks once. Issue digit \tx{2} without
\(\R\), selecting the second and fourth short blocks. Their combined
parity is the flag. This is the unguarded test of Lemma~\ref{lem:clock}.
On one, the data are restored and the following inactive tick reports.
On zero the four short words immediately after the test are
\((1,0,1,1)\). Digit \tx{a} without \(\R\) selects just the second,
restoring \(S(0)\) with \(q=0\).
The remaining \(H-45\) passes of index 12 restore the data and the head.

\parthead{Reading the report}
After \tx{L X}, read the first letters of successive pairs. Split
\tx{sA} runs at \tx{sP} cells. Runs 3, 4 and 5, numbered from zero,
are \(k\cat U,(v),B\). Recover (1) by applying \(T\), then read the
two stacks as in Section~\ref{sec:slots}. Reject malformed pairs, lengths
or slot layouts with \(\bot\). These finite tests need no source program. More explicitly, require
eleven nonempty runs, a singleton \(v\), equal power-of-two ring
lengths and a canonical stream with zero padding. In each clock pair
require the matching \tx{xP} suffix and in each block pair the
corresponding \tx{xA} or \tx{xB} suffix.

\sect{Correctness and resource bounds}\label{sec:proof}
\begin{proof}[Proof of Theorem~\ref{th:upper}]
Encode the canonical slots by (1), the state by Section~\ref{sec:join}
and the repeating selections by Lemma~\ref{lem:clock}. Interleave
them using the input convention of Section~\ref{sec:rules}.
All lengths and words are effectively determined.

At an execution boundary the stream represents the source stacks,
the paired address gives the current instruction and the pending byte
is an end. The control ring is aligned and the stored copies of \(k,t\)
are correct. Equation (2) ensures that lookup, Boolean evaluation and
addressing cause no unintended change at an interface. Lemmas
\ref{lem:exchange} and~\ref{lem:size} then give precisely the byte and
size operations of Sections~\ref{sec:slots}--\ref{sec:shrink}.
Compaction and at most one capacity change finish in finitely many
periods. The induction invariant follows with the successor address
and edited stacks. An initial halt merely scans unchanged stacks.

On a continuing computation every test gives zero. All other active
ticks capable of leaving \(h=1\) are followed by a reset. Blocks remain
nonempty and the clock ensures that each working pass has a pair.
Thus no false report or premature stop is possible. On halt the flag
gives one exactly at the completed boundary. The decoder returns the
two stacks there. Section~\ref{sec:block} proves uniqueness and the
subsequent halt at \(\letter E\).

\parthead{Size of the fixed part}
The ring needs \(H=O(b)\) positions even with a fresh pair for each
gate. Lemma~\ref{lem:look} costs \(O(mH)\) selections. The remaining
\(O(b)\) addressed operations each cost \(O(H)\), including rotations.
Consequently \(K=O(mb+b^2)=O(D(m))\). Neither \(H\) nor \(K\)
depends on stack contents or lengths.

\parthead{All intermediate words}
Counting the header, three front bits, two large blocks, the separate
bit, the ring and four short blocks gives initial length
\[
                    2(K+H+8C+9).
\]
By (3), \(C<4(s+2)\). The two large blocks have combined length
\(O(C)\) throughout, even between filters. The short blocks have
bounded length by the finite control words. In form \(W\) the clock
costs at most \(3K\) letters and every block bit costs two. A pass on
\(r\) letters increases length by at most \(2\lceil r/2\rceil\) even
partway through. At most four passes separate working forms. The same
order covers initialization, reporting and erasure. This proves both
space estimates.
\end{proof}

\parthead{Why a second compiler is harmless}
For a particular program any equivalent fixed schedule can be used
when its \(K+H\) is smaller. This choice can be made before seeing
any data. The estimates above use the uniform lookup throughout.

\parthead{Time and integer data}
There are \(O(C)\) sweeps of \(O(C)\) bytes per instruction. Each byte
costs at most \(K\) ticks of \(O(K+H+C)\) tag steps, giving
\(O_P((s+1)^3)\) steps at fixed \(P\). For ordinary binary inputs \(x,y\)
the initial data cost is \(O(1+\log_2(x+1)+\log_2(y+1))\).
Later space depends on how much data the program creates.

\sect{Counting distinct results}\label{sec:count}
\begin{proof}[Proof of Theorem~\ref{th:lower}]
Let \(k\ge1\), \(N=2^k\). For each function
\(f:\{0,\ldots,N-1\}\to\{0,1\}^k\) we construct a program that
prepends a table to an arbitrary \(n\)-bit word \(u\) on stack \(A\).
Stack \(B\) starts empty. Begin by pushing \(k\) zeroes on \(A\) as a
binary counter with the high bit on top.

\parthead{Dispatch}
A full binary tree pops the \(k\) counter bits from \(A\). Each
internal node uses one pop and two alternative pushes to save the bit
on \(B\). At the bottom, the push for index \(i\) points directly to
the writer for \(f(i)\). Stack \(B\) now has the low bit on top.
Unreachable empty branches can have any valid destination.

\parthead{Shared writers}
Provide a row for every nonempty binary word of length at most \(k\).
The row for \(wd\) pushes the last bit \(d\) onto \(A\) and transfers
to the row for \(w\), using the increment entry for the empty word.
The result above \(u\) is in the specified order.

\parthead{Increment}
Pop the saved counter from \(B\), low bit first, with initial carry
one. For each position and each of two carry states use a pop and
two alternative pushes onto \(A\). On bit \(d\) with carry \(c\), push
\(d\oplus c\) and continue with carry \(dc\). The high bit is again
on top. If there is no overflow, return to the root. Otherwise remove
the \(k\) wrapped zeroes and halt.

\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
\caph{Tree}&\caph{Writers}&\caph{Increment}&\caph{Setup and cleanup}&\caph{Halt}\\
\midrule
\(3(N-1)\)&\(\sum_{j=1}^k2^j=2N-2\)&\(6k\)&\(2k\)&\(1\)\\
\bottomrule
\end{tabular}
\end{center}

The total is \(5N-4+8k\) rows, counting even unused carry cases.
The final stacks are
\[
             \big(f(N-1)\cat f(N-2)\cat\cdots\cat f(0)\cat u,\ 
                      \varepsilon\big).
\]
At fixed \(k,n\), splitting the first \(kN\) bits into equal pieces
recovers \(f\), and the suffix recovers \(u\). These \(2^{kN+n}\)
answers require distinct starting words. If the maximum length is \(L\),
\[
 2^{kN+n}\le\sum_{i=0}^L q^i < q^{L+1},
 \qquad L\ge\frac{kN+n}{\log_2 q}-1 .
\]
For \(m\ge14\) take the largest \(k\) with \(5\cdot 2^k-4+8k\le m\).
Then \(N=\Theta(m)\) and \(k=\Theta(\log m)\), uniformly in \(n\).
This proves the bound, including the case \(n=0\).
\end{proof}
\parthead{A small count}
For \(k=2\) the construction uses 32 rows. There are four independently
chosen two-bit outputs. With \(n=3\) there are \(4^4\cdot 2^3=2{,}048\)
distinct answers. A two-letter target needs some word of at least
eleven letters, since there are only \(2^{11}-1\) shorter words.

\noindent
Together the theorems give worst-case initial length
\(\Theta(m\log_2(m+1)+n)\). Even an encoder that could precompute
all terminating answers in this family would face the same counting
argument.

\sect{Two reproducible runs}\label{sec:examples}
The asymptotic construction makes no attempt to minimize \(K\).
For the next two examples the compiler specializes the row lookup to
a Boolean circuit, reuses temporary pairs and packs selection pulses
more densely. The production table is unchanged. In both runs
\(H=128\) and \(K=2^{21}\). The clock alone occupies \(4{,}194{,}304\)
letters of the input. The constants are substantial.

\subsection*{Addition}
Use \(A\) for the interleaved low-to-high digits of two nonnegative
integers of equal padded width. Let \(B\) start empty. In the table,
\(A?\) and \(B?\) denote a pop with destinations in empty, zero, one
order. The notation \(B{+}d\) pushes \(d\) onto \(B\), and similarly
for \(A\). Each list gives row numbers.
\begin{center}\small
\begin{tabular}{@{}rcl@{\quad}rcl@{\quad}rcl@{}}
\toprule
\caph{Row}&\caph{Op}&\caph{Next}&\caph{Row}&\caph{Op}&\caph{Next}&\caph{Row}&\caph{Op}&\caph{Next}\\
\midrule
0&\(A?\)&10, 2, 3&5&\(A?\)&10, 8, 9&10&\(B?\)&14, 12, 13\\
1&\(A?\)&11, 4, 5&6&\(B{+}0\)&0&11&\(B{+}1\)&10\\
2&\(A?\)&10, 6, 7&7&\(B{+}1\)&0&12&\(A{+}0\)&10\\
3&\(A?\)&10, 7, 8&8&\(B{+}0\)&1&13&\(A{+}1\)&10\\
4&\(A?\)&10, 7, 8&9&\(B{+}1\)&1&14&halt&\\
\bottomrule
\end{tabular}
\end{center}
Rows 0 and 1 represent the carry. Rows 2--5 read the second bit.
Rows 6--9 push the low bit of the sum and choose the next carry.
Row 11 emits a final carry. Rows 10, 12 and 13 transfer the result
back to \(A\), low bit first.

For \(2+3\) the input is \(A=\tx{0111}\). The two pairs are
\((0,1),(1,1)\). They emit 1 and 0, followed by a carry of 1.
At the report the slot values are
\[
           0,\quad0,\quad0,\quad3,\quad2,\quad3,\quad14,\quad1 .
\]
The marked separator is 14. The data codes \(3,2,3\) give
\((\tx{101},\varepsilon)\), of numerical value five on \(A\).
The final singleton is the same as on every other halting run.

\subsection*{A round trip in capacity}
Starting empty, push zero and then one onto \(A\), pop twice
regardless of the bits returned and halt. The successive capacities at
completed edits are \(4,8,8,4\), with initial capacity 4. The final
slots are \(0,0,6,1\).

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
\caph{Run}&\caph{Input letters}&\caph{Periods entered}&\caph{Ticks to report}&\caph{Report letters}\\
\midrule
Addition&4,194,706&395&828,303,330&4,194,708\\
Round trip&4,194,642&139&291,163,145&4,194,644\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The last period ends early. A tick is a sequence of passes, each of
which performs many individual pair deletions.

\sect{Checks and limitations}\label{sec:checks}
\parthead{Local identities}
The supplementary checker \tx{certcheck.py} compares the production,
control, size and addition tables with the code. It builds a small physical
clock for a requested selection. It carries out every tag step of four
passes and compares the reconstructed blocks, header and shifted clock
with their expected values. The tests include the 128 KEEP and DROP
cases, both kinds of paired writes, the report test and 1,008 examples
of the sixteen-position size operation with four-bit large blocks.
The proof for arbitrary lengths is in Section~\ref{sec:size}.

\parthead{Program schedules}
The companion directory \tx{rotor} contains the numbered production
table, a reference slot controller, two compilers and the test scripts.
The command \tx{python3 uniform.py} checks a full scheduled period
symbolically for the one-row halt and the two programs of
Section~\ref{sec:examples}, restricted to valid addresses. For the
specialized addition schedule the decision diagram comparison in
\tx{equivalence.py} covers \(2^{31}\) assignments of the state, auxiliary
bits and received byte. These checks cover the controller interface.
The two-stack invariant and the behavior over unbounded runs require
the mathematical argument.

\parthead{Large examples}
Running \tx{bash run.sh} in \tx{rotor} rebuilds the sample inputs,
reconstructs the clock selections from the words and checks the
reports. The simulator accelerates the trajectory up to the report
by the pass identities. It runs again without the compiler's plan.
Starting at the reports, the erasure check uses literal pair deletions
and the table. Running \tx{python3 certcheck.py} with a frame file as argument
decodes it without a program. The two erasures take exactly \(4{,}194{,}708\) and
\(4{,}194{,}644\) steps. The accelerator limits large data blocks to
64 bits each and runs to 2,000 periods at most. These are test limits.

\parthead{Scope}
The next section describes the Lean proofs and their scope.
The manuscript has not undergone independent review.
The gap between a small alphabet and a small clock in absolute terms
remains substantial. A useful next comparison would fix the program
and vary the number of letters required by its schedule.

\parthead{Contributions}
OpenAI ChatGPT and Codex did most of the research work, including the
construction, mathematical arguments, Lean proofs, implementation, tests and
preparation of the manuscript, under the direction of Nikita Miropolskiy.

\sect{Code and formal verification}
\parthead{Reproduction}
The \href{https://github.com/nikat/ai-math-results/tree/565adda01a020638b0099c8e2f10af8432be14a4/results/2-tag}{proof sources and experiments} are in
\tx{results/2-tag} at commit
\par\smallskip\noindent{\small\tx{565adda01a020638b0099c8e2f10af8432be14a4}}.\par
From that directory, use Lean 4.37.1 and its standard library:
\begin{verbatim}
lake build SerialTag32
LEAN_NUM_THREADS=2 lake env leanchecker --verbose SerialTag32
\end{verbatim}
The file \tx{lean/SerialTag32.lean} imports the development and prints
the axioms of the principal results. The names below are relative to
the namespace \tx{SerialTag32}.

\parthead{Theorem~\ref{th:upper}}
For every nonempty numbered program and all pairs of bit strings,
\tx{Compact.upper} proves correctness and both space bounds for one
encoder, \tx{Compact.input}. The table has 32 distinct letters.
The lemma \tx{Compact.table\_ids} compares the productions with the
transcribed list of numeric rows. The theorem \tx{Compact.universal}
states the unique report, later halt at \(\letter{E}\), and silent
divergence properties. The source is the two-stack language of
Section~\ref{sec:model}. The standard tape simulation there is external
to the formalization.

\parthead{Space}
Write \(D_0(m)=m\lfloor\log_2(m+1)\rfloor\). Lean gives the bounds
\(2\cdot10^{27}(D_0(m)+n)\) initially and
\(2\cdot10^{150}(D_0(m)+s)\) during an instruction, including intermediate
deletions. These are conservative constants. The clock and control
terms in \tx{Compact.exact\_length} depend only on the program.
For \(m\ge1\), \(D(m)/2\le D_0(m)\le D(m)\).

\parthead{Theorem~\ref{th:lower}}
For \(m\ge1024\) and every \(n\ge0\), \tx{Lower.witness} exhibits an
instance of at most \(m\) rows and exactly \(n\) input bits whose
encoded length \(L\) satisfies \(D_0(m)+n\le384qL\).
It suffices that each initial word determine at most one answer and
that terminating computations give the right answer.
The theorem \tx{Compact.optimal} combines this bound at \(q=32\)
with the upper bound.

\parthead{Instruction lookup}
The formal proof uses the same productions, marked slots and resizing
controller. In place of the rotating scan in Section~\ref{sec:lookup},
the Lean compiler tabulates a transition on the address and 43 other
bits. Distinct keys let the matching row write into a blank destination.
This gives another schedule for the existence theorem. The sizes and
timings of the experimental schedules in Section~\ref{sec:examples}
remain separate finite checks.

\end{document}